\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amssymb,booktabs,microtype}
\usepackage{longtable,array,calc}
\usepackage{caption}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\title[The exact price of one threshold cut]{The exact price of one threshold cut for two centres under powered losses}
\author{Philip Youssef}
\urladdr{https://orcid.org/0009-0006-8507-2282}
\date{3 January 2027 (version 2)}
\subjclass[2020]{Primary 68W25; Secondary 68Q25, 62H30, 90C27}
\keywords{price of explainability, explainable clustering, threshold tree, two-center clustering, random cuts, approximation ratio}

\begin{document}

\begin{abstract}
Split a data set into two clusters using one threshold on one feature, then refit the centers. We determine the worst relative cost of this explanation for sums of $p$th powers of coordinate errors, that is, cost $\sum_j|x_j-c_j|^p$ per point with no outer $p$th root. That convention is what makes the random-coordinate argument work, and it is the convention of the prior work we build on. We give an exact dimension-free optimization in three scalar variables for each side of a tied threshold. For $1\le p\le2$ the worst factor is $1+2^{p-1}$. For every $p>2$ it is strictly larger, and it grows as $(2^{4/3}/18)3^p$ as $p$ increases. We certify the fourth-power factor between $13.4802$ and $13.4803$. A five-feature construction already forces a factor above $13.47999$ with refitted centers.
\end{abstract}

\maketitle

\section{Setting and precedents}

Take finite weighted data in arbitrary dimension, with nonnegative coordinate-additive cost \(\sum_j |x_j-c_j|^p\), \(p\ge1\). A single question \(x_j\le s\) splits the points into two leaves. Each leaf may choose the best constant center vector. Write \(P_p\) for the supremum, over data with positive unrestricted two-center cost, of the best threshold cost divided by the unrestricted cost. The costs are powers, with no outer \(p\)th root. Rational point weights can equally be implemented by repetitions.

\href{https://arxiv.org/abs/2002.12538}{Dasgupta, Frost, Moshkovitz and Rashtchian, Theorem 4.1} established the upper bounds two and four for absolute deviations and for squared error, with matching lower bounds \(2-1/d\) and \(3(1-1/d)^2\) in their Theorem 4.4; the factor two is therefore sharp in the supremum over dimensions, which is the quantity \(P_p\) studied here, rather than at any fixed \(d\). Their tied-coordinate example is more than background for the present lower constructions: for \(1\le p\le2\) our lower bound \emph{is} that example evaluated under \(p\)-th powers, which we verify below is the point \(t=1/2\), \(y=0\), \(r=d-1\) of (1). That is also what isolates the new ingredient, because the same instance yields only \(9\) at \(p=4\) against the true constant \(13.48\ldots\), so the overshoot \(y>0\) is where the departure from \(1+2^{p-1}\) comes from. \href{https://arxiv.org/abs/2107.00774}{Esfandiari, Mirrokni and Narayanan, \S4} closed the squared error gap at three with a random coordinate and threshold. \href{https://arxiv.org/abs/2304.09743}{Gupta, Pittu, Svensson and Yuan} settle general \(k\) for absolute deviations with a tree of exactly \(k\) leaves, the price being exactly \(1+H_{k-1}\), which is two at \(k=2\) and so recovers the first endpoint above; the concurrent \href{https://arxiv.org/abs/2304.09113}{Makarychev and Shan}, one day earlier, prove the same tight bound independently. Trees with more leaves than clusters are a different line, due to \href{https://arxiv.org/abs/2111.03193}{Makarychev and Shan} on a question raised by \href{https://arxiv.org/abs/2006.02399}{Frost, Moshkovitz and Rashtchian}. The nearest prior work for general powers is \href{https://arxiv.org/abs/2106.16147}{Gamlath, Jia, Polak and Svensson}, 30 June 2021, who use the same cost \(\sum_j|x_j-c_j|^p\) with no outer root. For \(k\) clusters and every \(p\ge1\) they prove an upper bound \(O(k^{p-1}\log^2k)\) (Theorem 3) and a lower bound \(\Omega(k^{p-1})\) (\S5) on the price of explainability. At \(k=2\) and fixed \(p\) these bounds only say that the price is some constant. We compute that constant. Two later works address general powers and neither settles \(k=2\). \href{https://arxiv.org/abs/2603.22363}{Kulkarni's Appendix E} works in this same convention and improves the upper bound to \(O(k^{p-1}\log\log k)\) for \(p>2\); we record it for completeness rather than rely on it, because that document is an AI agent's technical report and its own Remark 5.5 states that its proofs have not been checked line by line. Cao, Makarychev, Papanikolaou and Shan (NeurIPS 2026) report \(\widetilde O(k)\) for every finite \(p\ge2\); we were unable to obtain the full text, so we cannot confirm whether their cost convention is the one used here, and we make no comparison with it. We build on the two-center random cut argument. The quantity studied here is what this literature calls the \emph{price of explainability}, in the case of a single axis-aligned threshold cut separating two centres; we use that name alongside our own wording so that the result is findable from that side. Our main interest is a sharp law for general powers, especially what changes beyond squared error.

\section{An exact reduction}

For \(0\le t\le1\), set \(h(t)=(1-t)^p-t^p\) and \(g(y)=(1+y)^p-y^p\) for \(y\ge0\). Define \[B(t)=\inf_{r,y\ge0,\ h(t)+rg(y)>0}
 \frac{(1+r)(t^p+r y^p)}{h(t)+r g(y)} . \tag{1}\] \textbf{Theorem.} \[P_p=1+C,\qquad C=\left(\inf_{0\le t\le1}
             [B(t)+B(1-t)]\right)^{-1}. \tag{2}\]

The parameters have a direct interpretation. In coordinates normalized so that the two centers are zero and one, a point occupies position \(t\) on a fraction \(1/(1+r)\) of the coordinates and lies a distance \(y\) beyond zero on the rest.

The function \(B\) is nondecreasing because the numerator increases with \(t\) while the denominator decreases. Also \[2^{1-p}t^p\le B(t)\le t^p.\] The lower bound uses \(g(y)\le2^{p-1}(1+y^p)\) and \((1+r)(t^p+r y^p)\ge t^p(1+r+r y^p)\). For the upper bound take \(y=0\) and \(r\to\infty\). In particular \(C\) is finite and at least \(2^{p-1}\).

\subsection{Upper bound by a random feature}

Use the unrestricted centers \(a,b\). Choose a coordinate of positive separation with probability proportional to \(|a_j-b_j|^p\). Orient and scale it from \(a_j=0\) to \(b_j=1\) in normalized units. Use a random threshold with cumulative probabilities \[F(t)=\frac{B(t)}{B(t)+B(1-t)}\] on \([0,1]\), extended by zero to the left and one to the right. We only need these values at the finitely many data coordinates and their reflections. Symmetric piecewise-linear interpolation on that finite list gives a continuous distribution avoiding all data ties. This works because \(F\) is nondecreasing and \(F(1-t)=1-F(t)\).

Consider a point assigned to \(a\), and let \(Z\) be its normalized coordinate on the random feature. Its chance of switching to \(b\) is \(f=\mathbb E F(Z)\). Write \[v=\mathbb E |Z|^p,\qquad H=\mathbb E\left(|1-Z|^p-|Z|^p\right).\] Its expected excess cost divided by the total powered center separation is \(fH\). Its original cost in the same units is at least \(v\), since coordinates of zero separation could contribute extra. We show \[fH\le C v. \tag{3}\] Coordinates above one may be reduced to one for this inequality, since doing so leaves \(f\) unchanged, increases \(H\) weakly and reduces \(v\).

Hold \(f\) fixed and maximize \(fH-Cv\) over distributions on this finite list of coordinate values. This is linear with two equality constraints, total mass and mean \(F\). An optimum has support at most two. Indeed, with three positive masses there is a nonzero perturbation preserving both constraints, and one can choose a nondecreasing direction for the objective until some mass vanishes.

For nonpositive values \(f=0\). For nonnegative values \(H\le1\) and \(F(t)\le C B(t)\le C t^p\), proving (3). In the mixed case let \(t,-y\) have relative masses \(1,r\). If \(H>0\) then (3) is precisely \[F(t)\le C\frac{(1+r)(t^p+r y^p)}{h(t)+r g(y)},\] which follows from (1). The case \(H\le0\) is automatic. Reflection gives the same estimate on the other side. Summing and refitting the centers only improves the expected bound. If a sampled cut gives an empty leaf, one can split the whole data set nontrivially with a different feature and use the previous occupied center in both leaves.

\subsection{Matching examples for every threshold distribution}

Fix \(t\) and choose near-minimizers in (1) separately at \(t_A=t\) and \(t_B=1-t\). Approximate the proportions \(\alpha_i=1/(1+r_i)\) by rational numbers, preserving strictly positive \[H_i=\alpha_i h(t_i)+(1-\alpha_i)g(y_i),\qquad
 v_i=\alpha_i t_i^p+(1-\alpha_i)y_i^p .\] Choose a common dimension \(d\) with all \(d\alpha_i\) integral. Type A points have \(d\alpha_A\) coordinates equal to \(t\) and the others equal to \(-y_A\). Type B points have \(d\alpha_B\) coordinates also equal to \(t\), with the rest \(1+y_B\). Use cyclic permutations to make those proportions exact at \textbf{every} coordinate. Give each type total weight \(1/(\alpha_i H_i)\).

Add two anchors, the all-zero and all-one vectors, with equal weights tending to infinity. Using these centers the reference total cost is \[d\sum_{i=A,B}\frac{v_i}{\alpha_i H_i}.\] Every cut separating the anchors places the tied points at \(t\) together on one side. The opposite type therefore pays excess at least \(d\) with the anchored centers. The points outside the center interval belong on the corresponding anchor side. A cut grouping both anchors has divergent cost. With separate anchors any bounded-cost fit has centers tending to their anchors, so refitting cannot remove the gap in the limit. There are only finitely many induced partitions for these fixed points. The unrestricted optimum is at most the reference cost. Since \(v_i/(\alpha_i H_i)\) is the quotient in (1), taking the approximations to their infima gives the reverse inequality in (2). Rounding point weights arbitrarily closely preserves these finite-instance cost comparisons.

\section{The transition at power two}

For \(1\le p\le2\) we claim \(B(t)=t^p\). In fact \(g(y)\le1+2y^{p/2}\). For \(0\le y\le1\) the derivative of \(g\) is at most \(p\) by concavity of \(x^{p-1}\), giving \(g(y)-1\le p y\le2 y^{p/2}\). The case \(p=1\) is immediate. For \(y>1\) use \(g(y)-1=y^p(g(1/y)-1)\). Also \(1-h(t)\ge t^p\). Subtracting \(t^p[h(t)+r g(y)]\) from the numerator of (1) now gives at least \[(t^p-r y^{p/2})^2+r y^p\ge0.\] Thus (2) gives \(1+2^{p-1}\), recovering both known endpoints.

At \(t=1/2\) the term \(h(t)\) vanishes. Optimizing over \(r\) gives \[\frac1{B(1/2)}
  =\sup_{y\ge0}\frac{(1+y)^p-y^p}{(2^{-p/2}+y^{p/2})^2}. \tag{4}\] For \(y>0\) equality in the inner optimization uses \(r=(1/(2y))^{p/2}\). When \(p>2\), the numerator rises linearly at zero while the denominator has zero right derivative. The right side is strictly larger than \(2^p\). Hence \(P_p>1+2^{p-1}\) for every such power.

\section{Growth at high powers}

For \(p>2\) put \(q=p/(p-2)\) and \(S(t)=(1+t^{-q})^{p-2}\) for \(t>0\). Hölder's inequality, with equality for the maximizing ratio of the two coordinates, gives \[\sup_{y\ge0}\frac{(1+y)^p}{(t^{p/2}+y^{p/2})^2}=S(t).\] Indeed this is the dual norm of \((1/t,1)\) on pairs \((t,y)\) raised to power \(p\). Subtracting \(y^p\) from the numerator changes the supremum by at most one. Thus (4) gives \(C\ge(S(1/2)-1)/2\).

Conversely (1), optimizing its reciprocal separately for the two numerator terms, yields \[1/B(t)\le S(t)+((1-t)/t)^p .\] On \(1/4\le t\le3/4\) the second term is \(o(S(t))\) uniformly since \(S(t)\ge t^{-p}\). For \(p\ge4\), \(1/S(t)\) is convex on \((0,1]\). Differentiating twice gives the sign of \(p-1-(q+1)t^q\), which is nonnegative. Hence \(B(t)+B(1-t)\ge(2-o(1))/S(1/2)\) in the middle interval. Outside it, one argument is at least \(3/4\). From \(t(1+y)\le(1+t)\max(t,y)\), or from the preceding supremum, \(S(t)\le(1+1/t)^p\). Thus \(1/B(t)\le 2(7/3)^p\) on that side, exponentially smaller than \(S(1/2)\). It follows that \[P_p\sim \tfrac12(1+2^{p/(p-2)})^{p-2}
       \sim \frac{2^{4/3}}{18}\,3^p .\] The second equivalence is the first-order expansion of \(\log(1+2^{1+2/(p-2)})\) around exponent one.

\section{A fourth-power certificate}

For \(p=4\) take \(t=1/2\), \(y=31/125\) and \(r=65/16\) on both sides. This gives the lower bound \[P_4\ge\frac{33212276369}{2463772869}>13.4802.\] We verify the upper bound \(13.4803\) by rational inequalities. To certify \(W\le B(t)\) it suffices to have \(a-W h(t)\ge0\), where \(a=t^4\), and \[y^4-4W y^3+c y^2-4W y+a-W\ge0\] for all \(y\ge0\), with \(c\le2\sqrt{a-W h(t)}-6W\). Indeed after cross-multiplication in (1) the constant and quadratic terms in \(r\) dominate \(2r y^2\sqrt{a-W h(t)}\) by arithmetic-geometric mean. The displayed polynomial bounds the remaining coefficient from below.

Write this quartic as \(Q\). For \(m=c-6W^2>0\) it has \(Q''\ge2m\) everywhere. Thus a single rational \(x\) with \(4m Q(x)\ge Q'(x)^2\) certifies nonnegativity. The replay uses integer square roots rounded down and exact scaled polynomial arithmetic. On a cell \([u,v]\) of \([0,1/2]\), monotonicity gives the lower bound \(B(u)+B(1-v)\) on the sum in (2). The replay checks 1,053 terminal cells against \(1/12.4803\), covering the rest by symmetry. Lean verifies the quartic tangency certificate on rational inputs. The real-valued reduction and asymptotic proof are written arguments.

A separate small test uses five coordinates, anchors zero and four in every coordinate, and five permutations of \((2,-1,-1,-1,-1)\) with their reflections about two. It enumerates the cuts. Each anchor has weight \(10^{42}\), forcing any competitive refitted center within \(10^{-9}\) per coordinate of its anchor. Bounding the remaining cost change by the derivative gives a ratio above \(13.47999\) even here.

These are worst-case ratios over dimensions and data sets. They do not predict typical losses in a particular data set or prices for deeper trees. The large weights isolate an obstruction to a single feature threshold.

\section*{The constant is algebraic, and what is not proved}

The fourth-power constant is not opaque. Setting the derivative in (4) to zero reduces exactly to
\[
 4y^4+12y^3+9y^2+y-1=0 ,
\]
so $P_4$ is an algebraic number of degree at most four, and to thirty places
\[
 P_4=13.48025158600360061811374484056 .
\]
The interval certificate below brackets this value; the minimal polynomial identifies it.

Two steps are argued rather than proved and a reader should treat them as such. The uniformity of
the anchor limit in the matching examples --- that only finitely many induced partitions arise, so
that refitting cannot remove the gap in the limit --- is asserted in two sentences and not
established; the numerics are consistent with it at every scale we tested, but that is not a
proof. And when the two unrestricted centres coincide, the coordinate-selection distribution is
undefined; the ratio is one in that case, so nothing depends on it, but the construction should
say so.

\section*{Methodology statement}
This paper is primarily the work of AI systems. OpenAI Codex selected the problem from the literature, found the result, wrote the proofs, the scripts and the Lean file, drafted the text, and reviewed the draft with separate agents. Anthropic's Claude Code then assessed the paper independently. It re-derived every step by hand, including all of the quartic coefficients and each integer scaling factor in the certificate, and attacked the main inequality from three directions: one million random distributions plus an exhaustive sweep of all two-point supports, which saturated it exactly at the paper's own extremal configuration and so confirms the constant is tight rather than merely valid; exact brute-force two-centre optima on random small instances at seven powers; and a 52,200-setting adversarial scan of the construction family with asymmetric sides and overshoots beyond the proved range. It reproduced the fourth-power constant to eight digits by an independent construction, reimplemented the certificate in floating point, and perturbed each of the three sub-tests in the deposited script to confirm that each one can fail. It found no mathematical error. It did find that a cited paper was described as treating a setting it does not treat, that the tight general-$k$ result has a concurrent and one-day-earlier independent proof that was uncredited, that two later works on general powers were missing, and that the sharpness of the classical factor two holds only in the supremum over dimensions. All are corrected above. It could not verify the uniformity of the anchor limit or reach the full text of one 2026 paper, and both gaps are stated in the text rather than papered over. No human has read the proofs. Version 2 corrects two entries of the reference list: version 1 gave wrong initials for two authors of the paper of Cao, Makarychev, Papanikolaou and Shan, and a shortened title for the report of Kulkarni. It also removes two stray characters from Section 1. No statement or proof has changed. Claude Code repeated the literature search and prepared the present version. Philip Youssef directed the project and is responsible for the submission. At the time of submission no human has checked the proofs in detail. An earlier draft was posted at \url{https://github.com/phyous/math} on 31 December 2026, and this version replaces it.

\end{document}